\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[title]{appendix}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Peter Graham},
  pdftitle={Smooth chord-arc surfaces with small constant need not admit uniform bi-Lipschitz parametrizations}]{hyperref}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Sp}{\mathbb{S}}
\newcommand{\Ha}{\mathcal{H}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Lip}{Lip}

\title{Smooth chord-arc surfaces with small constant need not admit uniform bi-Lipschitz parametrizations}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 17, 2026}

\begin{document}
\maketitle

\begin{abstract}
For every integer $k\ge 2$, every $\gamma>0$ and every $L\ge 1$, we construct a smooth embedded copy $S$ of $\R^k$ in $\R^{k+1}$ equal to the flat hyperplane $\R^k\times\{0\}$ outside a compact set. For every $z\in S$ and every $r>0$, the unit normal has mean oscillation at most $\gamma$ on $S\cap B(z,r)$, and its average $m$ there satisfies $|(y-z)\cdot m|\le\gamma r$ for every $y$ in that patch. Each example admits a bi-Lipschitz parametrization for ambient Euclidean chord distance, but there is no $L$-bi-Lipschitz bijection from $S$ onto $\R^k$, so no bound depending only on $k$ and $\gamma$ is possible. This answers the uniform formulation of Heinonen and Semmes's Question~7 in the negative in every dimension $k\ge 2$, in line with Semmes's negative conjecture. We use finitely many sparse Kuiper-type corrugations whose added area is negligible compared with the surface area in balls at earlier local graph scales. Adapting Bishop's planar detour argument, we show that a common bi-Lipschitz bound would force, at late stages, paths in the parameter domain shorter than a fixed lower bound on the distance between their endpoints.

This work has not yet been reviewed by experts. The proof and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}
\medskip


\section{Introduction}

We show that Semmes's chord-arc condition with small constant~\cite[p.~172]{Sem91b}~\cite[pp.~403--404]{Sem91c} gives no uniform bi-Lipschitz bound for ambient chord distance. This failure occurs in every dimension $k\ge 2$, even for smooth copies of $\R^k$ flat outside a compact set.

Heinonen and Semmes~\cite[p.~3]{HS97} ask in Question~7 whether smooth chord-arc surfaces with small constant admit bi-Lipschitz parametrizations. They specify that the map $\Gamma\to\R^k$ should have
\begin{quote}
``bi-Lipschitz constant depending only on the parameters associated with the smooth chord arc surface $\Gamma$.''
\end{quote}
Semmes~\cite{Sem91b} conjectured that bi-Lipschitz parametrizations ``do not exist in general,'' and David, Pankka, and Tyson~\cite[pp.~9--11]{DPT25} recall this attribution and record Question~7 as open. Semmes~\cite[pp.~403--404]{Sem91c} assumes smoothness even at infinity but explicitly gives it no quantitative role, and lists as an open problem whether chord-arc surfaces with small constant always admit a bi-Lipschitz parameterization. We write $k\ge 2$ for the hypersurface dimension so that $n$ indexes scales.

Thus Question~7 asks whether, for small $\gamma>0$, there exists $L=L(k,\gamma)\ge 1$ such that every smooth $k$-dimensional chord-arc surface $S\subset\R^{k+1}$ with constant at most $\gamma$ admits an $L$-bi-Lipschitz bijection onto $\R^k$ for Euclidean chord distance. Each surface $S_p$ constructed here admits a bi-Lipschitz parametrization $X_p^{-1}$ for chord distance. Indeed, a smooth embedding that agrees with $x\mapsto(x,0)$ off a compact set has two-sided Lipschitz bounds by local derivative estimates, compactness away from the diagonal on bounded sets, and bounded displacement for distant pairs. Even at fixed $k$ and $\gamma$, the required constants are unbounded.

\begin{theorem}\label{thm:main}
For every integer $k\ge 2$, every $\gamma>0$, and every $L\ge 1$, there exists a smooth embedded copy $S$ of $\R^k$ in $\R^{k+1}$, equal to $\R^k\times\{0\}$ outside a compact set, with the following properties. For every $z\in S$ and every $r>0$, let
\[
m_{z,r}=\frac{1}{\Ha^k(S\cap B(z,r))}\int_{S\cap B(z,r)}\nu\,d\Ha^k
\]
denote the surface-area average of an oriented unit normal $\nu$ on $S\cap B(z,r)$. Here $B(z,r)=\{w\in\R^{k+1}:|w-z|<r\}$, and we do not rescale $m_{z,r}$ to unit length. The bounds below then also hold for closed balls, by letting $r'\downarrow r$. Then
\begin{equation}\label{eq:cassc}
\frac{1}{\Ha^k(S\cap B(z,r))}\int_{S\cap B(z,r)}|\nu-m_{z,r}|\,d\Ha^k\le\gamma,
\qquad
|(y-z)\cdot m_{z,r}|\le\gamma r \quad (y\in S\cap B(z,r)).
\end{equation}
Yet there is no $L$-bi-Lipschitz bijection from $S$ onto $\R^k$ with respect to ambient Euclidean chord distance.
\end{theorem}

Since $S$ coincides with $\R^k\times\{0\}$ outside a compact set, its one-point compactification $S\cup\{\infty\}$ is smooth in $\R^{k+1}\cup\{\infty\}\cong\Sp^{k+1}$, matching~\cite{Sem91c,DPT25}. A uniform distortion bound for bi-Lipschitz bijections $\phi\colon S\to\R^k$ would also contradict Theorem~\ref{thm:main}, since a dilation in the target equalizes the two Lipschitz constants to $\sqrt{\Lip(\phi)\Lip(\phi^{-1})}$. We use ambient Euclidean chord distance throughout. We make no claim about intrinsic distance or Heinonen--Semmes Question~6.

\subsection*{Relation to prior work}
Semmes introduced chord-arc surfaces with small constant in~\cite{Sem91a} and studied them further in~\cite{Sem91b,Sem91c}. In~\cite{Sem91b}, he proved homeomorphism to $\R^k$, obtained gradient estimates for parametrizations, and established quasisymmetric parametrizability in dimension two.

Toro studied surfaces with second fundamental form in $L^2$~\cite{Tor94} and a Carleson-type condition on Reifenberg flatness~\cite{Tor95}. David and Toro~\cite{DT12} developed a Reifenberg parametrization scheme with square-function criteria for bi-Lipschitz control. Merhej~\cite{Mer17,Mer20} obtained containment in bi-Lipschitz images under hypotheses including Poincar\'e-type inequalities and Carleson control of normal or tangent-plane oscillation.

On the negative side, Semmes~\cite[Theorems~1.3 and~1.10]{Sem96} constructed a $3$-dimensional Ahlfors regular quasiplane in $\R^4$ and a strong $A_\infty$ metric on $\R^3$ that are not bi-Lipschitz equivalent to $\R^3$ (neither result states an $A_1$ example). Our obstruction adapts the planar construction of Bishop~\cite{Bis07}, who answered Heinonen--Semmes Question~2 as posed by building an $A_1$ weight on $\R^2$ not comparable with any quasiconformal Jacobian~\cite[Theorem~1.1]{Bis07} and deduced the existence of an Ahlfors $2$-regular, linearly locally connected surface in $\R^3$ not bi-Lipschitz equivalent to $\R^2$~\cite[Corollary~1.2]{Bis07}. Bishop removes central squares from a nested $(L,M,N)$-grid and uses an averaged-detour ``good path lemma''~\cite[Lemma~2.2]{Bis07} to produce a rectifiable arc inside the image of a zero-area carpet. In dimension $k=2$, one might pass to a quasiconformal limit and compare its Jacobian to a sparse variant of Bishop's weight. Here finite-stage path estimates suffice in every dimension $k\ge 2$, using no singular limit and no weight noncomparability theorem.

\subsection*{Proof overview}
For fixed $k\ge 2$ and $\gamma>0$, we build decreasing compact Bishop-type sets $E_n\subset [0,1]^k$ with mesh $s_n$ and $|E_n|\to 0$ (Section~\ref{sec:cells}), and smooth proper embeddings $X_p\colon\R^k\to\R^{k+1}$ from $X_0(x)=(x,0)$ (Section~\ref{sec:surfaces}). Each step $X_{j-1}\mapsto X_j$ applies $k$ Kuiper-type corrugations~\cite{Kui55}, in the explicit Bessel-function form of~\cite{CDS12,BJLT12}, in $U_j=F_{n_j-1}$, bringing $g_{X_j}$ within $1/100$ of $b^j I$ on $E_{n_j}$ for $b=1+t^2$ with relative differential change at most $Ct$. Sparse indices $n_j$ keep later corrugation area negligible compared with surface area in balls at earlier local graph scales $r_i$, preserving~\eqref{eq:cassc} at every finite stage $S_p=X_p(\R^k)$.

For any $L$-bi-Lipschitz bijection $\phi\colon S_p\to\R^k$, the map $f=\phi\circ X_p$ obeys upper cell-diameter bounds and a bound $2L/\sqrt{a_n}$ on the ratio of pullback length to image length for nonconstant rectifiable paths in $f(E_n)$ (Section~\ref{sec:refinement}). Iterating Lemma~\ref{lem:refine} turns a chord across a fixed $m$-cell image into a path in $f(E_{n_p})$ of uniformly bounded length $\Lambda$, whose pullback has length at most $2Lb^{-p/2}\Lambda$, contradicting uniform equicontinuity of $\{X_p\}$ for large $p$ (Section~\ref{sec:contradiction}).

\section{Multiscale cubes and surviving sets}\label{sec:cells}

Fix an integer $k\ge 2$. Start with the closed unit cube $E_0=[0,1]^k\subset\R^k$ and mesh size $s_0=1$, and let $B_0=\partial E_0$. Inductively, for each integer $n\ge 1$, set
\[
M_n=n,\qquad N_n=3+2\lfloor n^{1/k}\rfloor,\qquad s_n=\frac{s_{n-1}}{7M_nN_n}.
\]
In each surviving closed cube $Q$ of $E_{n-1}$ of side length $s_{n-1}$, partition $Q$ into a $7^k$ grid of equal closed subcubes of side $s_{n-1}/7$. Subdivide its central subcube $Q_0$ into $M_n^k$ equal closed subcubes of side $s_{n-1}/(7M_n)$, and subdivide each of those into $N_n^k$ equal closed subcubes of side $s_n$. Since $N_n\ge 5$ is odd, each of the $M_n^k$ subcubes has a unique central subcube of side $s_n$, all of whose faces meet surviving subcubes. Remove the open middle cube of side $s_n$ from each of these $M_n^k$ subcubes, and tile the entire remainder of $Q$ by closed cubes of side $s_n$, retaining all boundaries.

Let $E_n$ be the union of all surviving closed $s_n$-cubes and $B_n$ the union of their boundaries. Then $E_n\subset E_{n-1}$ is compact, $B_{n-1}\subset B_n\subset E_n$, and at step $n$ a fraction $(7N_n)^{-k}$ of the volume of each surviving $(n-1)$-cube is removed. Hence the $k$-dimensional Lebesgue measure of $E_n$ satisfies
\[
|E_n|=\prod_{i=1}^n\bigl(1-(7N_i)^{-k}\bigr)\longrightarrow 0 \qquad (n\to\infty),
\]
because $N_i\le 5i^{1/k}$ implies $\sum_{i=1}^\infty (7N_i)^{-k}=\infty$ by comparison with the harmonic series. Let $F_n=\{x\in\R^k:\dist(x,E_n)<s_n\}$ be the open Euclidean $s_n$-neighborhood of $E_n$. Every point of $F_n$ lies in the concentric open cube of side $3s_n$ around some surviving $s_n$-cube of $E_n$, so $|F_n|\le 3^k|E_n|\to 0$. Moreover, $E_{n+1}\subset E_n$ and $s_{n+1}\le s_n/35<s_n$ imply $\overline{F}_{n+1}\subset F_n$ for every $n\ge 0$.

\section{Smooth surfaces by sparse Kuiper corrugations}\label{sec:surfaces}

For a smooth map $X\colon\R^k\to\R^{k+1}$, write $g_X=DX^T DX$ for its pullback metric tensor, and use the Euclidean operator norm on matrices. Fix $\gamma>0$, let $\omega_k$ be the volume of the unit ball in $\R^k$, and set
\[
C=10k,\qquad c_k=\frac{\omega_k}{2\cdot 4^k},\qquad H=4kC+2+\frac{2}{c_k}.
\]
Choose $t>0$ small enough (depending only on $k$ and $\gamma$) that:
\begin{enumerate}
\item[(a)] every $q\in[0,\sqrt{2}\,t]$ lies in the smooth inversion domain of $J_0(\alpha)=(1+q^2)^{-1/2}$ with $|\alpha|\le 2q$ and $\sqrt{1+q^2}\le 3/2$;
\item[(b)] $2Ct<1/2$, $(1+2t)/(1-2Ct)\le 2$, $b:=1+t^2<2$, $(C+2)t<1/2$, and $(1+Ct)^k-1\le 2kCt$;
\item[(c)] $(1-Ct)^k\omega_k 4^{-k}-t\ge c_k$ and $\max(2H,4C+4+H)t\le\gamma$.
\end{enumerate}
Call a smooth embedding $X\colon\R^k\to\R^{k+1}$ \emph{standard at infinity} if $X(x)=(x,0)$ outside a compact set.

\begin{lemma}[Smooth step lemma]\label{lem:step}
Let $X\colon\R^k\to\R^{k+1}$ be a smooth embedding standard at infinity such that $0.9aI\le g_X\le 1.1aI$ on an open set $U\subset\R^k$, where $a\ge 1$. For every smooth cutoff $\chi\in C_c^\infty(U)$ with $0\le\chi\le 1$ and every $\epsilon,\eta>0$, under condition~\textup{(a)} on $t$ there exists a smooth immersion $Y\colon\R^k\to\R^{k+1}$ equal to $X$ outside $\supp\chi$ such that $\|Y-X\|_\infty<\eta$ and, everywhere on $\R^k$,
\begin{equation}\label{eq:step}
\|g_Y-g_X-t^2a\chi^2 I\|_\infty<\epsilon,
\qquad
|D(Y-X)v|\le Ct|DXv| \quad (v\in\R^k).
\end{equation}
\end{lemma}

We construct $\{X_p\}_{p\ge 0}$ recursively. Set $X_0(x)=(x,0)$ and $r_0=\infty$. Given a smooth proper embedding $X_i\colon\R^k\to\R^{k+1}$ standard at infinity with image $S_i=X_i(\R^k)$, choose for $i\ge 1$ a radius $0<r_i\le\min(1,r_{i-1}/2)$ such that at every $z\in S_i$, $S_i$ contains a smooth graph of slope at most $t$ over the tangent $k$-disk $D_z(8r_i)\subset T_z S_i$ covering $S_i\cap B(z,6r_i)$. Such $r_i$ exists by the inverse function theorem, properness, and compactness of the curved part of $S_i$.

At stage $j=i+1$, pick an integer $n_j\ge 3$ (with $n_j>2n_{j-1}$ if $j\ge 2$) large enough that, with $U_j=F_{n_j-1}$,
\begin{equation}\label{eq:sparse}
2^{k+1}b^{jk/2}|U_j|<2^{-j}t\min(1,r_i)^k.
\end{equation}
Choose $\chi_j\in C_c^\infty(U_j)$ with $0\le\chi_j\le 1$ and $\chi_j\equiv 1$ on a neighborhood of $\overline{F}_{n_j}$. Apply Lemma~\ref{lem:step} to $X_i$ on $U_j$ with $a=b^i$, $\epsilon=2^{-j}/100$, and
\begin{equation}\label{eq:disp}
\eta=2^{-j}\min\bigl(t\min(1,r_i),\,s_{n_j-1}\bigr),
\end{equation}
producing $X_j$ with $\|X_j-X_i\|_\infty<\eta$.

\begin{lemma}\label{lem:embed}
Under conditions~\textup{(a)} and~\textup{(b)} on $t$, for every $j\ge 0$ the map $X_j\colon\R^k\to\R^{k+1}$ is a smooth proper embedding standard at infinity, and its pullback metric satisfies
\begin{equation}\label{eq:metric}
\|g_{X_j}-W_j I\|_\infty\le\frac{1}{100},
\qquad
W_j=1+\sum_{\ell=1}^j(b-1)b^{\ell-1}\chi_\ell^2.
\end{equation}
\end{lemma}

From~\eqref{eq:metric} we have $W_j\le b^j$, so $\|g_{X_j}\|_\infty\le 2b^j$ and the area density satisfies $\sqrt{\det g_{X_j}}\le 2^kb^{jk/2}$ everywhere.

\begin{lemma}[Ball lemma]\label{lem:ball}
Under conditions~\textup{(a)--(c)} on $t$, every finite stage $S_p=X_p(\R^k)$ ($p\ge 0$), every $z\in S_p$, and every $r>0$ satisfy
\[
\frac{1}{\Ha^k(S_p\cap B(z,r))}\int_{S_p\cap B(z,r)}|\nu-m_{z,r}|\,d\Ha^k\le 2Ht,
\qquad
|(y-z)\cdot m_{z,r}|\le (4C+4+H)tr
\]
for all $y\in S_p\cap B(z,r)$. In particular,~\eqref{eq:cassc} holds for every $p\ge 0$.
\end{lemma}

Lemmas~\ref{lem:step}, \ref{lem:embed}, and~\ref{lem:ball} are proved in Appendix~\ref{app:smooth}. Briefly, Lemma~\ref{lem:step} applies $k$ high-frequency Kuiper-type corrugations~\cite{Kui55} in the explicit Bessel-function form of~\cite{CDS12,BJLT12}; Lemma~\ref{lem:embed} verifies~\eqref{eq:metric} by induction and injectivity by integrating~\eqref{eq:step} along lifted graph segments; and Lemma~\ref{lem:ball} controls balls of radius $r_{i+1}\le r<r_i$ using the tail area bound~\eqref{eq:sparse} and displacement bound~\eqref{eq:disp}.

\section{Chart estimates and finite-stage path refinement}\label{sec:refinement}

In $\R^k$, $B(x,r)$ and $\overline{B}(x,r)$ denote open and closed Euclidean balls, and $B_{k-1}$ denotes a ball in $\R^{k-1}$. For each integer $n\ge 0$, define the accumulated stretch factor
\[
a_n=b^{\#\{j\ge 1:\,n_j\le n\}}.
\]
Note that $a_0=1$, $1\le a_n/a_{n-1}\le b<2$, and $a_{n_p}=b^p$. Fix a finite stage $p\ge 1$ and suppose there exists an $L$-bi-Lipschitz bijection $\phi\colon S_p\to\R^k$ ($L\ge 1$) for ambient Euclidean chord distance, meaning $L^{-1}|u-w|\le |\phi(u)-\phi(w)|\le L|u-w|$ for all $u,w\in S_p$. Put $f=\phi\circ X_p\colon\R^k\to\R^k$. Since $X_p\colon\R^k\to S_p$ and $\phi\colon S_p\to\R^k$ are homeomorphisms, $f$ is a homeomorphism of $\R^k$.

\begin{lemma}[Chart estimates and ball-image lemma]\label{lem:chart}
For every integer $n$ with $0\le n\le n_p$:
\begin{enumerate}
\item[(i)] If $x,y\in\R^k$ satisfy $|x-y|\le\sqrt{k}\,s_n$, then $|f(x)-f(y)|\le 4\sqrt{k}\,L\sqrt{a_n}\,s_n$.
\item[(ii)] Every rectifiable path $\Gamma$ in $f(E_n)$ pulls back via $f^{-1}$ to a rectifiable path in $E_n$ of length at most $(2L/\sqrt{a_n})\,\ell(\Gamma)$.
\item[(iii)] If a closed ball $\overline{B}(x,r)$ is contained in $E_n$, then $B\bigl(f(x),r\sqrt{a_n}/(2L)\bigr)\subset f(B(x,r))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $j_0=\#\{j\ge 1:n_j\le n\}\in\{0,\dots,p\}$, so $a_n=b^{j_0}$. By~\eqref{eq:metric}, $\|g_{X_{j_0}}\|_\infty\le b^{j_0}+1/100\le 2a_n$, so $\|DX_{j_0}\|_{\mathrm{op}}\le 2\sqrt{a_n}$ everywhere. For each $j$ with $j_0<j\le p$, we have $n_j>n$, hence $s_{n_j-1}\le s_n$, and~\eqref{eq:disp} gives $\|X_j-X_{j-1}\|_\infty\le 2^{-j}s_n$. Summing over $j=j_0+1,\dots,p$ yields $\|X_p-X_{j_0}\|_\infty\le s_n$. Since $\sqrt{a_n}\ge 1$ and $\sqrt{k}\ge 1$,
\[
|X_p(x)-X_p(y)|\le 2\sqrt{a_n}|x-y|+2s_n\le 2\sqrt{k}\sqrt{a_n}\,s_n+2s_n\le 4\sqrt{k}\sqrt{a_n}\,s_n,
\]
and multiplying by $L$ proves~(i).

(ii) Parametrize $\Gamma\colon[0,\ell(\Gamma)]\to f(E_n)$ by arc length. Since $\phi^{-1}$ is $L$-Lipschitz for chord distances, $\beta=\phi^{-1}\circ\Gamma\colon[0,\ell(\Gamma)]\to X_p(E_n)$ is $L$-Lipschitz, so $|\beta'(s)|\le L$ almost everywhere. Because $X_p$ is a smooth proper embedding, its inverse $X_p^{-1}\colon S_p\to\R^k$ is smooth, so $\alpha=X_p^{-1}\circ\beta$ is Lipschitz on $[0,\ell(\Gamma)]$ with $DX_p(\alpha(s))\alpha'(s)=\beta'(s)$ almost everywhere. Every $\ell\ge 1$ with $n_\ell\le n$ satisfies $E_n\subset E_{n_\ell}\subset\overline{F}_{n_\ell}$, where $\chi_\ell\equiv 1$. Hence $W_p\ge a_n$ on $E_n$, and~\eqref{eq:metric} gives $g_{X_p}\ge(a_n-1/100)I\ge (a_n/4)I$ on $E_n$. Therefore $|\alpha'(s)|\le (2/\sqrt{a_n})|\beta'(s)|\le 2L/\sqrt{a_n}$ almost everywhere, and integrating proves~(ii).

(iii) Since $f$ is a homeomorphism, $f(B(x,r))$ is open and $f(\overline{B}(x,r))\subset f(E_n)$ is closed. Any straight segment from $f(x)$ to a point outside $f(B(x,r))$ has a first exit point $w^*\in\partial f(B(x,r))=f(\partial B(x,r))$, and the closed segment $[f(x),w^*]$ lies in $f(\overline{B}(x,r))\subset f(E_n)$. Its pullback joins $x$ to $f^{-1}(w^*)\in\partial B(x,r)$ and therefore has length at least $r$. By~(ii), $|w^*-f(x)|\ge r\sqrt{a_n}/(2L)$, proving~(iii).
\end{proof}

We now prove the $k$-dimensional finite-stage adaptation of Bishop's good path lemma~\cite[Lemma~2.2]{Bis07}. Define
\begin{equation}\label{eq:APm}
A=200\sqrt{k}\,L^2,\qquad
P_k=\frac{\omega_{k-1}5^{k-1}}{\omega_k 3^k},\qquad
m=\bigl\lceil\max\bigl(100,(100A)^k\bigr)\bigr\rceil.
\end{equation}

\begin{lemma}[Refinement lemma]\label{lem:refine}
Let $m<n\le n_p$. Every polygonal path in $f(E_{n-1})$ with vertices in $f(B_{n-1})$ can be replaced by a polygonal path in $f(E_n)$ with the same endpoints and vertices in $f(B_n)$ whose length is at most
\[
1+3M_n^{-2}+80P_k(A/N_n)^{k+1}
\]
times the length of the original path.
\end{lemma}

\begin{proof}
Write $M=M_n=n$, $N=N_n=3+2\lfloor n^{1/k}\rfloor$, and set
\[
S=\sqrt{a_{n-1}}\,s_{n-1},\qquad h=\frac{S}{100L},\qquad D=\frac{h}{M},\qquad d=\frac{2\sqrt{k}\,LS}{MN}.
\]
Because $n>m\ge\max(100,(100A)^k)$ and $N>n^{1/k}$, we have $D/h=1/n<1/100$ and $d/D=A/N<1/100$.

Fix a surviving $(n-1)$-cube $Q$ of $E_{n-1}$ and its central seventh $Q_0$. Every $x\in Q_0$ satisfies $\overline{B}(x,3s_{n-1}/7)\subset Q\subset E_{n-1}$ and $B(x,3s_{n-1}/7)\subset\operatorname{int}(Q)$, so Lemma~\ref{lem:chart}(iii) at level $n-1$ gives
\begin{equation}\label{eq:clearance}
\dist\bigl(f(Q_0),\R^k\setminus\operatorname{int}f(Q)\bigr)\ge\frac{3S}{14L}>20h.
\end{equation}
Every $s_n$-cube $K\subset Q$ (whether surviving or removed, taken with its boundary) has diameter $\sqrt{k}\,s_n$, so Lemma~\ref{lem:chart}(i) at level $n$ and $a_n/a_{n-1}\le b<2$ give
\[
\diam f(K)\le 4\sqrt{k}\,L\sqrt{a_n}\,s_n=\frac{4\sqrt{a_n/a_{n-1}}}{7}\cdot\frac{\sqrt{k}\,LS}{MN}\le d,
\]
since $4\sqrt{2}/7<2$. Because $f(Q)\setminus f(B_n)$ is a disjoint union of open image $s_n$-cells of diameter at most $d$, every straight segment of length $2d$ inside $f(Q)$ intersects $f(B_n)$. For each of the $M^k$ subcubes $R\subset Q_0$ of side $s_{n-1}/(7M)$, let $c=f(c_0)$ be the image of its center $c_0$. Its removed open $s_n$-cube $H$ satisfies $f(\overline{H})\subset\overline{B}(c,d)$. Since the closed balls $\overline{B}(c_0,s_{n-1}/(14M))\subset R\subset E_{n-1}$ have pairwise disjoint open interiors $B(c_0,s_{n-1}/(14M))\subset\operatorname{int}(R)$, Lemma~\ref{lem:chart}(iii) at level $n-1$ implies that the open balls $B(c,S/(28LM))$ are pairwise disjoint and lie in $f(Q_0)$. As $1/28>3/100$, the balls $B(c,3D)$ are pairwise disjoint subsets of $f(Q_0)$.

It suffices to refine a single straight edge $e$ of the given polygonal path, with endpoints in $f(B_{n-1})$. We carry out the replacement in three steps.

\emph{Step 1: Cutting the edge into intervals.}
For each parent $(n-1)$-cube $Q$, mark the closed set of arc-length parameters along $e$ lying within Euclidean distance $2h$ of $f(Q_0)$, and let $I_Q$ be its closed $h$-neighborhood along $e$. Since the endpoints of $e$ lie on $f(B_{n-1})$, which is disjoint from $\operatorname{int}f(Q)$, \eqref{eq:clearance} implies that every marked point is at distance at least $18h$ from $\R^k\setminus\operatorname{int}f(Q)$ and from both endpoints of $e$. Hence $I_Q$ stays at distance at least $17h$ from $\R^k\setminus\operatorname{int}f(Q)$ and is a finite union of closed intervals of length at least $2h$. Different parents yield disjoint intervals because their sets $\operatorname{int}f(Q)$ are disjoint. Every portion of $e$ outside $\bigcup_Q I_Q$ is unmarked and therefore avoids all removed cubes. In each component interval $[a,b']$ of $I_Q$, the initial and final subintervals of length $h$ are unmarked (apart from their inner endpoints). Since $2d<2\cdot 10^{-4}h<h/10$, we may choose new vertices on $f(B_n)$ along $e$ at arc-length coordinates $a_1\in[a,a+h/10]$ and $b_1\in[b'-h/10,b']$; the kept outer segments $[a,a_1]$ and $[b_1,b']$ are unmarked and avoid all holes.

\emph{Step 2: Parallel shift and ramps.}
Choose Euclidean coordinates on $\R^k$ so that $e$ lies on the first axis, with $[a,b']$ corresponding to $[a,b']\times\{0\}$. Because $2D<17h$, the cylinder $[a,b']\times\overline{B}_{k-1}(0,2D)$ lies inside $\operatorname{int}f(Q)$. For each transverse offset $y\in\R^{k-1}$ with $|y|\le D$, the segments $[a+h/3,a+h/2]\times\{y\}$ and $[b'-h/2,b'-h/3]\times\{y\}$ have length $h/6>2d$ and thus contain points $(u_1,y)$ and $(u_2,y)$ of $f(B_n)$. Join $(a_1,0)$ to $(u_1,y)$ and $(u_2,y)$ to $(b_1,0)$ by straight ramps, and join $(u_1,y)$ to $(u_2,y)$ horizontally. Every point on either ramp projects to an unmarked point of $e$ (at distance $>2h$ from $f(Q_0)$) while having transverse norm at most $D<h$, so both ramps avoid $f(Q_0)$ and all holes. Each ramp has horizontal length at least $h/3-h/10>h/5$ and transverse displacement at most $D$. By the elementary bound $\sqrt{u^2+z^2}-u\le z^2/(2u)$ for $u>0$, the combined excess length of the two ramps over their horizontal spans is at most
\[
2\cdot\frac{D^2}{2(h/5)}=\frac{5D^2}{h}=\frac{5h}{M^2}\le\frac{3(b'-a)}{M^2},
\]
since $b'-a\ge 2h$.

\emph{Step 3: Detours and averaging.}
Let $\mathcal{C}$ be the set of hole centers $c=(c_x,c_\perp)$ of $Q$ whose closed ball $\overline{B}(c,d)$ meets the cylinder $[a,b']\times\overline{B}_{k-1}(0,D)$. For each $c\in\mathcal{C}$, some point $(x_0,0)$ on the axis lies within $D+d<2h$ of $c\in f(Q_0)$, so $x_0$ is marked and lies in $[a+h,b'-h]$. Since $|c_x-x_0|\le D+d$ and $4D+d<h/2$, the ball $B(c,3D)$ projects horizontally into $[a+h/2,b'-h/2]\subset[u_1,u_2]$, and its transverse distance to the axis is at most $D+d+3D<5D$. Comparing the volume of the pairwise disjoint balls $B(c,3D)$ ($c\in\mathcal{C}$) with that of the cylinder $[a,b']\times B_{k-1}(0,5D)$ gives
\[
|\mathcal{C}|\le\frac{(b'-a)\omega_{k-1}(5D)^{k-1}}{\omega_k(3D)^k}=P_k\frac{b'-a}{D}.
\]

Fix a transverse unit vector $e_\perp\in\R^{k-1}$. For a given offset $y\in\overline{B}_{k-1}(0,D)$, we detour around a center $c\in\mathcal{C}$ whenever $|y-c_\perp|\le d$. For each such charged center, the segments $[c_x-D,c_x-D/2]\times\{y\}$, $[c_x+D/2,c_x+D]\times\{y\}$, and $[c_x-d,c_x+d]\times\{c_\perp+5de_\perp\}$ all lie inside $B(c,3D)\subset f(Q_0)$ and have length at least $2d$, so they contain points $p_-(c)=(x_-,y)$, $p_+(c)=(x_+,y)$, and $p_0(c)=(x_0,c_\perp+5de_\perp)$ of $f(B_n)$. Replace the horizontal segment $[p_-(c),p_+(c)]$ by the two straight legs $[p_-(c),p_0(c)]$ and $[p_0(c),p_+(c)]$. Both legs stay inside the convex ball $B(c,3D)$, hence avoid every other hole by disjointness. Each leg has horizontal length at least $D/2-d$ and transverse displacement at most $5d+|c_\perp-y|\le 6d$, so its transverse slope has norm at most $6d/(D/2-d)$. Over $[c_x-d,c_x+d]$, every point $(x,w)$ on either leg satisfies $|x-x_0|\le 2d$ and hence
\[
(w-c_\perp)\cdot e_\perp\ge 5d-\frac{12d^2}{D/2-d}>d,
\]
since $d/D<1/100$; thus both legs avoid $\overline{B}(c,d)$. Moreover, the excess length of the two legs is at most
\[
2\cdot\frac{(6d)^2}{2(D/2-d)}=\frac{36d^2}{D/2-d}\le 80\frac{d^2}{D}.
\]
Any two distinct charged centers $c,c'$ on the line at offset $y$ have $|c-c'|\ge 6D$ and $|c_\perp-c'_\perp|\le 2d$, so $|c_x-c'_x|\ge\sqrt{36D^2-4d^2}>5D$, ensuring that the replaced intervals $[x_-,x_+]\subset[c_x-D,c_x+D]$ are pairwise disjoint inside $[u_1,u_2]$. Every hit of $[u_1,u_2]\times\{y\}$ on a removed cube belongs to some charged $c\in\mathcal{C}$ and lies inside $[x_-,x_+]$, so the modified path lies in $f(E_n)$ with vertices in $f(B_n)$.

For every $y\in\overline{B}_{k-1}(0,D)$, the total detour excess on $[a,b']$ is bounded above by the finite sum of ball indicators
\[
\Phi(y)=\sum_{c\in\mathcal{C}}80\frac{d^2}{D}\,\mathbf{1}_{\overline{B}_{k-1}(c_\perp,d)}(y),
\]
which does not depend on the choice of grid vertices. Averaging $\Phi$ over $\overline{B}_{k-1}(0,D)$ multiplies each term by at most $(d/D)^{k-1}$, giving
\[
\frac{1}{\omega_{k-1}D^{k-1}}\int_{\overline{B}_{k-1}(0,D)}\Phi(y)\,dy\le 80|\mathcal{C}|\frac{d^{k+1}}{D^k}\le 80P_k(b'-a)\left(\frac{d}{D}\right)^{k+1}.
\]
Hence there exists $y\in\overline{B}_{k-1}(0,D)$ whose total detour excess is at most $80P_k(b'-a)(A/N)^{k+1}$. Combining ramps and detours on each disjoint interval $[a,b']$ along $e$ and summing over all edges proves the lemma.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:contradiction}

Fix $k\ge 2$ and $\gamma>0$. Choose $t>0$ small enough to satisfy Lemmas~\ref{lem:step}, \ref{lem:embed}, and~\ref{lem:ball}, and fix the resulting sequence of smooth surfaces $S_p=X_p(\R^k)$ and scale indices $n_p$ ($p\ge 1$). By Lemmas~\ref{lem:embed} and~\ref{lem:ball}, every $S_p$ is a smooth embedded copy of $\R^k$ in $\R^{k+1}$, equal to $\R^k\times\{0\}$ outside a compact set, satisfying~\eqref{eq:cassc} for all $z\in S_p$ and $r>0$.

Now fix any $L\ge 1$, and define $A$, $P_k$, and $m$ by~\eqref{eq:APm}. Note that $n_1\ge 3$ and $n_j>2n_{j-1}$ imply $n_p>p$ for all $p\ge 1$. Consider any stage $p\ge m+1$ (so $n_p>m$), and suppose for contradiction that there exists an $L$-bi-Lipschitz bijection $\phi\colon S_p\to\R^k$. Put $f=\phi\circ X_p$.

Fix a surviving $m$-cube $Q_*\subset E_m$ (independent of $p$) with center $x_*$. Follow a straight line through $f(x_*)$ in both directions until its first exit from the open set $f(\operatorname{int}Q_*)$. This gives a straight chord $[f(x),f(y)]\subset f(Q_*)\subset f(E_m)$ with endpoints $f(x),f(y)\in f(\partial Q_*)\subset f(B_m)$. Since $|x-y|\le\sqrt{k}\,s_m$, Lemma~\ref{lem:chart}(i) at level $m$ bounds the chord length above by
\[
U=4\sqrt{k}\,L\sqrt{a_m}\,s_m.
\]
Since $\overline{B}(x_*,s_m/2)\subset Q_*\subset E_m$ and $B(x_*,s_m/2)\subset\operatorname{int}Q_*$, Lemma~\ref{lem:chart}(iii) at level $m$ implies that each ray from $f(x_*)$ travels at least $\sqrt{a_m}\,s_m/(4L)$ before exiting $f(\operatorname{int}Q_*)$, so the chord length is bounded below by
\[
F=\frac{\sqrt{a_m}\,s_m}{2L}.
\]
Notice that $U$ and $F$ depend only on $k$, $\gamma$, $L$, and the fixed sequence, not on $p$.

To separate $x$ and $y$ uniformly in $p$, set
\[
J=\max\!\left(0,\left\lceil\log_2\frac{8L}{F}\right\rceil\right),
\qquad
\delta=\frac{F}{4Lb^{J/2}}.
\]
Let $q=\min(J,p)$. By~\eqref{eq:metric}, $\|DX_q\|_{\mathrm{op}}\le 2b^{q/2}\le 2b^{J/2}$ everywhere, so $X_q$ is $2b^{J/2}$-Lipschitz. By~\eqref{eq:disp}, $\|X_j-X_{j-1}\|_\infty\le 2^{-j}$ for every $j\ge 1$, so $\|X_p-X_q\|_\infty\le\sum_{j=J+1}^p 2^{-j}\le 2^{-J}$. Therefore
\[
F\le |f(x)-f(y)|\le L|X_p(x)-X_p(y)|\le L\bigl(2b^{J/2}|x-y|+2\cdot 2^{-J}\bigr).
\]
Since $2^{-J}\le F/(8L)$, the tail term is at most $F/4$, whence $2Lb^{J/2}|x-y|\ge 3F/4>F/2$ and thus $|x-y|\ge\delta$.

On the other hand, applying Lemma~\ref{lem:refine} inductively for $n=m+1,\dots,n_p$ replaces the chord $[f(x),f(y)]$ by a polygonal path $\Gamma$ in $f(E_{n_p})$ with the same endpoints $f(x),f(y)$ and length at most
\[
\ell(\Gamma)\le U\prod_{n=m+1}^{n_p}\left(1+\frac{3}{n^2}+80P_k\left(\frac{A}{N_n}\right)^{k+1}\right).
\]
Using $1+u\le e^u$, $N_n>n^{1/k}$, and integral comparison on $[m,\infty)$ for both $\sum_{n>m}n^{-2}\le m^{-1}$ and $\sum_{n>m}n^{-(k+1)/k}\le km^{-1/k}$, we obtain
\[
\ell(\Gamma)\le U\exp\!\left(\frac{3}{m}+80P_kA^{k+1}km^{-1/k}\right)=:\Lambda,
\]
again independent of $p$. Finally, set
\[
p_0=\max\!\left(m+1,\left\lceil\frac{2\log(4L\Lambda/\delta)}{\log b}\right\rceil\right).
\]
For every $p\ge p_0$, we have $a_{n_p}=b^p$ and $b^{p/2}\ge 4L\Lambda/\delta$, so Lemma~\ref{lem:chart}(ii) at level $n_p$ pulls $\Gamma$ back to a path from $x$ to $y$ of length at most
\[
\frac{2L}{\sqrt{a_{n_p}}}\,\ell(\Gamma)\le 2Lb^{-p/2}\Lambda\le\frac{\delta}{2}.
\]
Hence $|x-y|\le\delta/2$, contradicting $|x-y|\ge\delta$. Thus no stage $S_p$ with $p\ge p_0$ admits an $L$-bi-Lipschitz bijection onto $\R^k$, completing the proof of Theorem~\ref{thm:main}.

\begin{appendices}
\section{Proofs of the smooth-surface lemmas}\label{app:smooth}

\begin{proof}[Proof of Lemma~\ref{lem:step}]
We add $h^2\,dx_i^2$, where $h=t\sqrt{a}\,\chi$, successively for $i=1,\dots,k$ by Kuiper-type corrugations~\cite{Kui55}, in the explicit Bessel-function form of Conti, De Lellis, and Sz\'ekelyhidi Jr.~\cite[Lemma~2]{CDS12} and Borrelli, Jabrane, Lazarus, and Thibert~\cite{BJLT12}. Let $Z$ be the current smooth immersion (initially $Z=X$), with columns $Z_j=\partial_j Z$. Project $Z_i$ orthogonally onto the orthogonal complement of $\operatorname{span}\{Z_j:j\ne i\}$ to write $Z_i=W+uT$, where $W\in\operatorname{span}\{Z_j:j\ne i\}$, $|T|=1$, and $u>0$. Since $u=\min\{|DZv|:v_i=1\}$, the height $u$ is at least the least singular value of $DZ$. Let $N$ be the oriented unit normal to $Z$. Set $R=\sqrt{u^2+h^2}$ and $q=h/u$, and define the ideal replacement for the $i$th column by
\[
Z_i^*(x,s)=W(x)+R(x)\bigl(\cos(\alpha(x)\sin s)\,T(x)+\sin(\alpha(x)\sin s)\,N(x)\bigr).
\]
The mean $\frac{1}{2\pi}\int_0^{2\pi}\cos(\alpha\sin s)\,ds=J_0(\alpha)=1-\alpha^2/4+O(\alpha^4)$ is analytic in $\alpha^2$ with nonzero derivative at $0$, while $(1+q^2)^{-1/2}=1-q^2/2+O(q^4)$. For $q$ sufficiently small, inversion gives a smooth function $\alpha=q\sqrt{2+O(q^2)}$ satisfying $J_0(\alpha)=(1+q^2)^{-1/2}=u/R$ (as in~\cite[Lemma~2, eqs.~(1.29)--(1.30) in the authors' version]{CDS12} and~\cite{BJLT12}) and $|\alpha|\le 2q$. The mean of $\sin(\alpha\sin s)$ vanishes by oddness.

Hence $Z_i^*(x,s)-Z_i(x)=(R-u)T+R\bigl((\cos\theta-1)T+(\sin\theta)N\bigr)$ with $\theta=\alpha(x)\sin s$ is smooth, $2\pi$-periodic in $s$, of zero mean in $s$, vanishes wherever $h=0$, and by orthogonality of $T$ and $N$ satisfies
\begin{align*}
|Z_i^*(x,s)-Z_i(x)|
&\le (R-u)+R\sqrt{(\cos\theta-1)^2+\sin^2\theta}
=(R-u)+2R\left|\sin\frac{\theta}{2}\right|\\
&\le (R-u)+R|\alpha|\le h+2h\sqrt{1+q^2}\le 4h,
\end{align*}
using $R-u\le h$, $R|\alpha|\le 2h\sqrt{1+q^2}$, and $\sqrt{1+q^2}\le 3/2$ from condition~\textup{(a)}. Let $P(x,s)=\int_0^s(Z_i^*(x,\tau)-Z_i(x))\,d\tau$ be its $2\pi$-periodic primitive with $P(x,0)=0$, and set
\[
Z_{\mathrm{new}}(x)=Z(x)+\lambda^{-1}P(x,\lambda x_i)
\]
for a large frequency $\lambda>0$ chosen after $Z$ is fixed. By orthogonality of $W,T,N$, the ideal column matrix $DZ^*$ (obtained by replacing $Z_i$ with $Z_i^*$) has Gram matrix exactly $g_Z+h^2 e_ie_i^T$. Moreover, $DZ_{\mathrm{new}}(x)=DZ^*(x,\lambda x_i)+\lambda^{-1}D_xP(x,\lambda x_i)$. Since $P$ is compactly supported in $x\in\supp\chi$ and periodic in $s$, choosing $\lambda$ sufficiently large ensures that $\|\lambda^{-1}P\|_\infty<\eta/k$, $\|\lambda^{-1}D_xP\|_{\mathrm{op}}<t\sqrt{a}$, and (by uniform continuity of $A\mapsto A^T A$ on bounded matrices)
\[
\|g_{Z_{\mathrm{new}}}-(g_Z+h^2 e_ie_i^T)\|_\infty<\frac{\min(\epsilon,0.01)}{k}.
\]

At each intermediate stage the accumulated metric error relative to $g_X+\sum_{r<i}h^2 e_re_r^T$ is below $0.01$. Since $g_X\ge 0.9aI$ on $U$, $a\ge 1$, and each ideal increment is positive semidefinite, every intermediate pullback metric satisfies $g_Z\ge (0.9a-0.01)I\ge (a/2)I$ on $U$. Thus the least singular value of $DZ$ on $U$ stays at least $\sqrt{a/2}$, keeping $q=h/u\le\sqrt{2}t$ uniformly small throughout all $k$ waves. After all $k$ waves, the triangle inequality gives the first bound in~\eqref{eq:step}. Each wave changes the differential in operator norm by at most $4h+t\sqrt{a}\le 5t\sqrt{a}$ on $U$ and by $0$ outside $\supp\chi$. Summing over $i=1,\dots,k$, on $U$ we have $|D(Y-X)v|\le 5kt\sqrt{a}|v|\le Ct|DXv|$ since $|DXv|\ge\sqrt{0.9a}|v|$ and $5/\sqrt{0.9}<10$; outside $\supp\chi$ we have $D(Y-X)=0$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:embed}]
First note why the uniform graph radius $r_i>0$ exists for any smooth proper embedding $X_i$ standard at infinity: locally $S_i$ is a graph of slope below $t/10$ over its tangent plane, which projects to graphs of slope at most $t$ over nearby tangent planes with uniform margin while excluding other sheets on a smaller ambient ball; finitely many patches cover the compact curved part, and outside a larger compact set $S_i$ is flat.

We now induct on $j$; the base $j=0$ is immediate. Assuming the claim for $i=j-1$, every $\ell\le i$ satisfies $n_\ell\le n_j-1$ and thus $U_j=F_{n_j-1}\subset\overline{F}_{n_\ell}$, where $\chi_\ell\equiv 1$. Hence $W_i=b^i$ on $U_j$, and~\eqref{eq:metric} at stage $i$ gives $0.9b^iI\le g_{X_i}\le 1.1b^iI$ on $U_j$, justifying Lemma~\ref{lem:step} with $a=b^i$. Adding $t^2b^i\chi_j^2I=(b-1)b^{j-1}\chi_j^2I$ yields $W_jI$ with cumulative error at most $\sum_{\ell=1}^j 2^{-\ell}/100<1/100$.

For injectivity, suppose $X_j(x)=X_j(y)$. By~\eqref{eq:disp}, $|X_i(x)-X_i(y)|\le 2\|X_j-X_i\|_\infty<t\min(1,r_i)$, so $X_i(y)$ lies in the slope-$\le t$ graph of $S_i$ over $T_{X_i(x)}S_i$ (for $i=0$, $S_0$ is flat). Lifting the projected straight segment in $T_{X_i(x)}S_i$ onto $S_i$ and pulling back via $X_i^{-1}$ gives a smooth curve $\alpha$ from $x$ to $y$ whose $X_i$-image has length at most $\sqrt{1+t^2}|X_i(x)-X_i(y)|\le 2|X_i(x)-X_i(y)|$. Integrating~\eqref{eq:step} along $\alpha$ yields
\[
|(X_j(y)-X_j(x))-(X_i(y)-X_i(x))|\le 2Ct|X_i(x)-X_i(y)|.
\]
Since $X_j(x)=X_j(y)$ and $2Ct<1$, we conclude $X_i(x)=X_i(y)$ and hence $x=y$. Because $X_j$ is an injective smooth immersion equal to $X_0$ outside a compact set, it is a smooth proper embedding standard at infinity.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ball}]
Fix $p\ge 0$, $z\in S_p$, and $r>0$. If $r\le r_p$ (which includes $p=0$), then $S_p\cap B(z,r)$ lies in a graph of slope at most $t$ over $T_z S_p$. Hence $|\nu(y)-\nu(z)|\le t\le 2t$ and $|(y-z)\cdot\nu(z)|\le tr$ for all $y\in S_p\cap B(z,r)$. Averaging gives $|m_{z,r}-\nu(z)|\le 2t$, and the triangle inequality yields both bounds since $H>2$.

Suppose now that $r>r_p$, and choose the unique index $0\le i<p$ with $r_{i+1}\le r<r_i$. Write $X=X_i$, $Y=X_{i+1}$, $Z=X_p$, let $z=Z(x)$, and set $v=\nu_X(x)$. By~\eqref{eq:disp}, for $j\ge i+2$ we have $r_{j-1}\le r_{i+1}\le\min(1,r)$, so
\[
\|Z-Y\|_\infty\le\sum_{j=i+2}^p 2^{-j}tr_{i+1}\le tr.
\]
Let $T=\bigcup_{j=i+2}^p\supp\chi_j$ (empty if $p=i+1$). Partitioning $T$ by the largest index $j\in\{i+2,\dots,p\}$ with $q\in\supp\chi_j$, we note that $Z$ agrees with $X_j$ on an open neighborhood of each such piece, so its area density there is at most $2^kb^{jk/2}$. By~\eqref{eq:sparse},
\[
\Ha^k(Z(T))\le\sum_{j=i+2}^p 2^kb^{jk/2}|U_j|\le\sum_{j=i+2}^p 2^{-j}tr_{i+1}^k\le tr^k.
\]
If $T\ne\emptyset$, then $T\subset U_{i+2}$ and the area density of $Y=X_{i+1}$ is at most $2^kb^{(i+2)k/2}$, so~\eqref{eq:sparse} likewise gives $\Ha^k(Y(T))\le tr^k$.

Now consider any $q\in\R^k$ with $Z(q)\in B(Z(x),r)$. Then $|Y(q)-Y(x)|\le r+2\|Z-Y\|_\infty\le (1+2t)r$. If $i>0$, then by~\eqref{eq:disp},
\[
|X(q)-X(x)|\le (1+2t)r+2\cdot 2^{-(i+1)}tr_i\le 3r_i<6r_i,
\]
placing $X(q)$ in the slope-$\le t$ graph of $S_i$ over $T_{X(x)}S_i$; for $i=0$, $S_0$ is already a plane. Integrating~\eqref{eq:step} along the lifted straight segment as in Lemma~\ref{lem:embed} gives
\begin{equation}\label{eq:chord}
|(Y(q)-Y(x))-(X(q)-X(x))|\le 2Ct|X(q)-X(x)|.
\end{equation}
Hence $|X(q)-X(x)|\le(1+2t)r/(1-2Ct)\le 2r$ by~\textup{(b)}. Because $X(q)$ lies on a graph of slope at most $t$ over $T_{X(x)}S_i$, we have $|(X(q)-X(x))\cdot v|\le 2tr$. Combined with~\eqref{eq:chord} and $\|Z-Y\|_\infty\le tr$, this yields
\[
|(Z(q)-Z(x))\cdot v|\le 2tr+2Ct(2r)+2tr=(4C+4)tr.
\]

Next we bound $|\nu_Z(q)-v|$ for $q\notin T$ with $Z(q)\in B(Z(x),r)$. Since $T$ is closed, $Z=Y$ near $q$, so $\nu_Z(q)=\nu_Y(q)$. Choosing an oriented orthonormal basis $e_1,\dots,e_k$ of $T_{X(q)}S_i$ and vectors $v_\alpha$ with $DX(q)v_\alpha=e_\alpha$, inequality~\eqref{eq:step} gives $DY(q)v_\alpha=e_\alpha+w_\alpha$ with $|w_\alpha|\le Ct$. In $\Lambda^k\R^{k+1}$, the exterior product changes by at most $(1+Ct)^k-1\le 2kCt$ by~\textup{(b)}. Normalizing a nonzero vector $u$ changes its distance to a unit vector $u_0$ by at most a factor of $2$, because $|u/|u|-u_0|\le |1-|u||+|u-u_0|\le 2|u-u_0|$. Therefore $|\nu_Y(q)-\nu_X(q)|\le 4kCt$. Adding the graph variation $|\nu_X(q)-v|\le 2t$ gives $|\nu_Z(q)-v|\le (4kC+2)t$ off $T$.

For a lower bound on $\Ha^k(S_p\cap B(Z(x),r))$, lift the tangent disk $D_{X(x)}(r/4)\subset T_{X(x)}S_i$ to a subset $G\subset S_i$ of the slope-$\le t$ graph. Every point $X(q)\in G$ satisfies $|X(q)-X(x)|\le\sqrt{1+t^2}(r/4)\le r/2$, so by the same segment estimate~\eqref{eq:chord} (valid throughout this graph) and $\|Z-Y\|_\infty\le tr$ we have $|Z(q)-Z(x)|\le (1/2+Ct+2t)r<r$, whence $Z(X^{-1}(G))\subset S_p\cap B(Z(x),r)$. By~\eqref{eq:step}, $|DYv|\ge(1-Ct)|DXv|$ everywhere, so passing from $X$ to $Y$ multiplies $k$-dimensional area by at least $(1-Ct)^k$. Since orthogonal projection onto $T_{X(x)}S_i$ is $1$-Lipschitz, $\Ha^k(G)\ge\omega_k(r/4)^k$. Discarding $T$, where $Z=Y$ on its complement, leaves
\[
\Ha^k(S_p\cap B(Z(x),r))\ge \Ha^k(Y(X^{-1}(G)))-\Ha^k(Y(T))\ge\bigl((1-Ct)^k\omega_k 4^{-k}-t\bigr)r^k\ge c_kr^k
\]
by~\textup{(c)}.

Finally, bounding $|\nu_Z-v|$ by $2$ on $Z(T)$ and by $(4kC+2)t$ off $Z(T)$ gives
\[
\frac{1}{\Ha^k(S_p\cap B(z,r))}\int_{S_p\cap B(z,r)}|\nu_Z-v|\,d\Ha^k\le (4kC+2)t+\frac{2tr^k}{c_kr^k}=Ht.
\]
Hence $|m_{z,r}-v|\le Ht$. Applying the triangle inequality to $|\nu_Z-m_{z,r}|$ and $|(Z(q)-Z(x))\cdot m_{z,r}|$ completes the proof.
\end{proof}
\end{appendices}

\end{document}